\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem,needspace}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Convex neural codes are undecidable in dimensions three and higher},
  pdfauthor={Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\pos}{\mathbb{R}_{>0}}
\newcommand{\vtx}{\boldsymbol{p}}
\newcommand{\lft}{\mathcal{L}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\code}{\operatorname{code}}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\trans}{^{\mathsf T}}
\definecolor{curve}{RGB}{37,68,110}
\definecolor{chord}{RGB}{0,98,87}
\definecolor{orbit}{RGB}{167,54,17}

\title{Convex neural codes are undecidable\\in dimensions three and higher}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For each fixed $d\ge3$, it is undecidable whether a finite neural
code has a realization by open convex sets in $\R^d$. The same
holds for closed convex sets, and for open convex sets in unspecified
finite dimension. In each case the negative instances are not
computably enumerable. We reduce Hilbert's tenth problem to a finite
disjunction of exact codes. If the input polynomial has an integer
zero, at least one of these codes has a bounded rational polyhedral
realization.

We homogenize one designated set, take a linear image, and form
the closure of a hyperplane section. In affine coordinates this
closure contains $(t,t^2)$ for each input variable $t$. Six central
projections translate the parameter by $-1$. A single supporting
line then forces $t$ to be an integer. Even for codes with rational
polyhedral models, the number of labels gives no computable bound
on the semialgebraic complexity needed for the designated set.

With translations in both directions a finite code determines the
entire closed section in the extracted coordinates. In every such
realization the designated set alone defines the integers over the
real field with parameters.
\end{abstract}

\tableofcontents

\section{Recognition of convex codes}\label{sec:intro}

Each point of $\R^d$ records a word in a family $U_1,\ldots,U_n$
of sets, namely the indices of the sets containing it. Write
\[
 \code(U_1,\ldots,U_n)
   =\bigl\{\{i\in[n]\mid p\in U_i\}\bigm|p\in\R^d\bigr\},
 \qquad [n]=\{1,\ldots,n\}.
\]
Thus the word $\{1,2\}$ requires a point of $U_1\cap U_2$ outside
every other set. An intersection can be nonempty even when the
corresponding word is absent. This distinction lets a finite code
prescribe inclusions between regions.

We take as input a family $C\subseteq 2^{[n]}$ containing $\varnothing$.
A realization has code exactly $C$. We consider two conventions, all
sets open and convex, or all sets closed and convex. In either case
we can make the sets bounded. Choose one point for each word and
intersect all sets with a large box containing the chosen points in
its interior. Use an open box in the first case and a closed box in
the second. Outside the box the only word is $\varnothing$.

Chen, Frick and Shiu asked whether one can decide open convex
realizability in some finite dimension \cite[Question~4.5]{CFS}.
In the plane Bukh and Jeffs obtained a decision procedure for both
conventions \cite[Theorem~1]{BJ}. They showed that polygons, or their
interiors in the open case, suffice, with a computable bound on the
total number of vertices. Once such a bound is available, the
realization problem can be expressed by a sentence over the real field.

\begin{theorem}\label{thm:main}
Fix $d\ge 3$ and either convention. From an integer polynomial one
can compute a finite list of codes with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If the polynomial has an integer zero, some code on the list has
a bounded rational polyhedral realization in $\R^d$.
\item If it has no integer zero, no code on the list has a convex
realization of the chosen type in $\R^d$.
\end{enumerate}
In the open case the same list works in every dimension $d\ge 3$,
and in \textup{(ii)} it excludes every finite dimension.
Consequently, in each fixed dimension $d\ge 3$, and also for open
sets in unspecified finite dimension, the nonrealizable codes are
not computably enumerable.
\end{theorem}

A rational polyhedral set is given by finitely many affine inequalities
with rational coefficients, all strict in the open convention and all
weak in the closed convention. Closed sets may have lower dimension.
The theorem gives a disjunctive truth-table reduction. The list is
computed before any answers are known, and one affirmative answer
suffices. For any class between bounded rational polyhedral and
general convex realizations of the same type, the negative instances
are again not computably enumerable.

The obstruction to a bound of the planar kind already occurs in a
single member of the family. Say that a subset of $\R^d$ has
\emph{complexity at most $b$} if membership is determined by the
signs of at most $b$ real polynomials of degree at most $b$.
We allow any Boolean rule on these signs.

\begin{theorem}\label{thm:complexity}
Fix $d\ge3$ and either convention. For every computable function
$b\colon\mathbb N\to\mathbb N$ there exist an integer $n$ and a code
on $n$ labels with a designated label $U$ satisfying both conditions
below.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item The code has a bounded rational polyhedral realization in $\R^d$.
\item In every convex realization of the chosen type in $\R^d$,
$U$ has no description of complexity at most $b(n)$, even if the
other sets may have arbitrary complexity.
\end{enumerate}
\end{theorem}

A finite code can even force one set to define the integers.
We allow real parameters in definitions.

\begin{theorem}\label{thm:tame}
There is a finite code with a bounded open convex realization in
$\R^3$ and a designated label $U$ such that in every open convex
realization in any finite dimension, the real field expanded by $U$
defines $\Z$. For each fixed $d\ge3$ there is a code with a compact
convex realization in $\R^d$ having the same property in every closed
convex realization in $\R^d$.
\end{theorem}

The geometric starting point is D'Ambrosio's construction of an
open convex code with no open polyhedral realization in any dimension
\cite{DA}. He used pairs of convex sets to specify affine separators
and a sequence of central projections to force an irrational rotation
on a section. The resulting ellipse rules out polyhedra. Here the
transformation preserves a parabola and translates its parameter.
A point on the parabola can then be tested against a single chord,
as many times as its parameter requires. The same test explains
both the absence of a computable bound and the occurrence of $\Z$.

\section{The integer test and its supporting lines}\label{sec:test}

Write $X=(x,y,w)\trans$ in $\R^3$. Rays with $w>0$ meet the
plane $w=1$ in a single point. For $s,t\in\R$ put
\begin{equation}\label{eq:par}
 \vtx(t)=(t,t^2,1)\trans,\qquad
 A_s=\begin{pmatrix}1&0&s\\2s&1&s^2\\0&0&1\end{pmatrix}.
\end{equation}
Then $A_s\vtx(t)=\vtx(t+s)$ and $A_s A_t=A_{s+t}$.
The line through $(0,0)$ and $(1,1)$ has equation $y=x$.
A closed convex cone $S$ will be required to satisfy
\begin{equation}\label{eq:test}
 S\subseteq\{y\ge x\},\qquad
 t\ge1,\ \vtx(t)\in S\ \Longrightarrow\ \vtx(t-1)\in S .
\end{equation}
If $t\ge0$ and $\vtx(t)\in S$, applying the second condition
$\lfloor t\rfloor$ times puts $\vtx(u)$ in $S$ for
$u=t-\lfloor t\rfloor$. The first gives $u^2\ge u$.
In $[0,1)$ this leaves only $u=0$.
Figure~\ref{fig:chords} shows the obstruction for $t=5/2$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.24cm,y=.53cm,font=\small,>=Stealth]
 \fill[chord!8] (-1,1)--(0,0)--(1,1)--(2,4)--(3,9)--(3,9.7)--(-1,9.7)--cycle;
 \draw[->,black!65] (-1.28,0)--(3.38,0) node[right] {$x$};
 \draw[->,black!65] (0,-.67)--(0,10.25) node[above] {$y$};
 \draw[curve,thick,densely dashed,domain=-1.12:3.1,samples=100]
   plot (\x,{\x*\x});
 \draw[chord,line width=1.05pt] (-1,1)--(0,0)--(1,1)--(2,4)--(3,9);
 \draw[orbit,line width=1.35pt] (0,0)--(1,1);
 \foreach \x in {-1,0,1,2,3}{
    \fill[chord] (\x,{\x*\x}) circle (1.7pt);
    \node[below] at (\x,-.13) {$\x$};}
 \foreach \x in {.5,1.5,2.5}{\fill[orbit] (\x,{\x*\x}) circle (1.8pt);}
 \draw[orbit,->,thick,shorten >=3pt,shorten <=3pt]
    (2.5,6.25) .. controls (2.42,3.86) and (2.02,2.27) .. (1.5,2.25);
 \draw[orbit,->,thick,shorten >=3pt,shorten <=3pt]
    (1.5,2.25) .. controls (1.42,.67) and (1.03,.13) .. (.5,.25);
 \node[chord,align=center] at (1.05,7.1) {Region above the\\integer chords};
 \node[curve,right] at (3.01,8.1) {$y=x^2$};
 \draw[curve,thin] (3.05,8.1)--(2.84,8.0656);
 \node[orbit] at (.49,2.6) {$y=x$};
 \draw[orbit,thin] (.49,2.18)--(.49,.55);
\end{tikzpicture}
\caption{The orbit of the point with parameter $5/2$ reaches $3/2$
and then $1/2$. At the last point $y=1/4$ lies below the chord
$y=x$. The arrows show two steps of $A_{-1}$.
The shading anticipates the region above all integer chords.
The test uses only $y\ge x$.}
\label{fig:chords}
\end{figure}

The projections will give a little more than \eqref{eq:test}.
Whenever a step is required at $\vtx(t)$, the same linear map will
carry all nearby points of $S$ into $S$. This local information
determines supporting lines along the entire orbit. For $j\in\Z$ let
\begin{equation}\label{eq:ell}
 \ell_j(X)=y-(2j+1)x+j(j+1)w=\ell_0(A_{-j}X).
\end{equation}
In the plane $w=1$, the equation $\ell_j=0$ gives the line
through $(j,j^2)$ and $(j+1,(j+1)^2)$.

\begin{lemma}\label{lem:support}
Suppose $S$ is a convex cone in $\{y\ge x\}$ containing $\vtx(j)$.
If $A_{-j}$ carries a neighborhood of $\vtx(j)$ in $S$ into $S$,
then $\ell_j\ge0$ on $S$.
\end{lemma}
\begin{proof}
For $X\in S$ and sufficiently small $\varepsilon>0$, the point
$\vtx(j)+\varepsilon X$ lies in that neighborhood. Hence
\[
 0\le\ell_0\bigl(A_{-j}(\vtx(j)+\varepsilon X)\bigr)
   =\ell_0(\vtx(0))+\varepsilon\ell_j(X)=\varepsilon\ell_j(X).
 \qedhere
\]
\end{proof}

For example, if the local step holds at the integers $1,\ldots,m$
and $\vtx(m)\in S$, then $\vtx(0),\ldots,\vtx(m)$ all belong to $S$.
Finite composition gives the hypothesis of Lemma~\ref{lem:support}
at each of these points. For $m\ge2$ the first three rays span
$\R^3$, and each of $\ell_0,\ldots,\ell_{m-1}$ cuts out a distinct
facet, since it vanishes on two consecutive independent rays.
Thus a large integer forces many sides in \emph{every} such section.

It remains to obtain these local linear maps from words in a finite
code. The first task is to recover the coordinates in which the
parabola and its chords have the equations above.

\section{From exact words to affine coordinates}\label{sec:signs}

\subsection{Specifications and sign pairs}

A label stands for one set of a realization. At a point we may test
any Boolean formula in the labels. A \emph{specification} is a finite
collection of requirements that such a formula hold everywhere or
somewhere. For example, $A\cap B\subseteq E$ forbids every word
containing $A,B$ and omitting $E$.

\begin{lemma}\label{lem:codes}
From a specification one can compute the list of all exact codes
containing $\varnothing$ that satisfy it. A family with the empty
word satisfies the specification if and only if its code is on the list.
\end{lemma}
\begin{proof}
Enumerate the subfamilies of $2^{[n]}$ containing $\varnothing$.
Test a universal requirement on every word and an existential
requirement by searching the family for a witness. Each formula has
a truth value determined by the word at the point in question.
\end{proof}

This elementary observation allows the number of sides of a
realizing polyhedron to depend on an unknown integer solution.
Only the set itself needs a label.

Fix a convex domain label $D$. We represent an affine function by
a row acting on homogeneous coordinates. For each intended row $h$
introduce two labels $P_h,N_h\subseteq D$. Their geometry will
supply a separating affine function $a_h$. Inside $D$ the
strict states $+$ and $-$ mean membership in just $P_h$ or just
$N_h$, respectively. Require both to occur and put $J_h=P_h\setminus N_h$.
The third state, denoted by $Z_h$, depends on the convention.

For open sets require $P_h\cap N_h=\varnothing$ and put
$Z_h=D\setminus(P_h\cup N_h)$. Separation gives an affine function
$a_h$ strictly positive on $P_h$ and strictly negative on $N_h$,
since the two sets are open. Fix one such separator for each pair.
Positive rescaling of this choice is immaterial. In particular,
\begin{equation}\label{eq:zero}
 p\in D,\quad a_h(p)=0\quad\Longrightarrow\quad p\in Z_h .
\end{equation}
The gap between the sets may contain points where $a_h$ is nonzero.
This is why the direction of \eqref{eq:zero} matters.

For closed sets require $P_h\cup N_h=D$ and put $Z_h=P_h\cap N_h$.
We next force $Z_h$ to be an actual hyperplane section. This is the
only part of the construction that uses a prescribed ambient dimension.

\subsection{Exact cuts for closed sets}

Fix $d\ge3$. First require $d+1$ nonempty labels
$L_0,\ldots,L_d\subseteq D$. For each bipartition of their indices
into nonempty parts, require two disjoint convex labels containing
the respective subfamilies. Any choice of one point in each $L_i$
is affinely independent. Indeed, the positive and negative parts of
an affine dependence would give intersecting convex hulls, and
indices with coefficient zero could be placed on either side.
Thus $D$ has interior. Conversely, a simplex in $D$, with its
vertices as the $L_i$ and the two complementary faces for each
bipartition, supplies the required labels.

\begin{lemma}\label{lem:sun}
A finite specification by closed convex sets in $\R^d$ forces a
nonempty label $B$ to have affine dimension at most $d-1$ and admits
every $(d-1)$-dimensional parallelepiped as $B$.
\end{lemma}
\begin{proof}
Require $B\ne\varnothing$ and introduce $d+1$ convex sets $C_i$
and a convex set $T$ subject to
\[
 C_i\cap C_j=B\quad(i\ne j),\qquad
 T\cap B=\varnothing,\qquad T\cap C_i\ne\varnothing\quad(1\le i\le d+1).
\]
These labels and $B$ may extend outside $D$. Take $p_i\in T\cap C_i$.
If $o\in\inter B$, then $(1-\varepsilon)p_i+\varepsilon o$
belongs to $\inter C_i$ for $0<\varepsilon<1$. The interiors
form an open convex sunflower, meaning that their pairwise
intersections all equal $\inter B$. By Jeffs's sunflower theorem
\cite[Corollary~2.1]{J}, the convex hull of the perturbed points
meets $\inter B$. Yet $\conv\{p_i\}$ is a compact subset of $T$
at positive distance from the closed set $B$, and sufficiently
small perturbations preserve disjointness.

For the converse let $B=[0,1]^{d-1}\times\{0\}$. For $i<d$ put
$p_i$ in the same hyperplane, with $i$th coordinate $-1$ and
all other horizontal coordinates $1/d$. Give $p_d,p_{d+1}$ all
horizontal coordinates $-1$ and last coordinates $1,-1$,
respectively. Set $C_i=\conv(B\cup\{p_i\})$ and $T=\conv\{p_i\}$.
Outside $B$ each flat petal has only its own coordinate negative.
The remaining two petals leave $B$ on opposite sides of its
hyperplane. The sum of the horizontal coordinates is negative
throughout $T$, proving disjointness. An affine change of coordinates
gives the general case.
\end{proof}

For each pair require $P_h\cap N_h\subseteq B_h$ with fresh labels
as in Lemma~\ref{lem:sun}. Take a hyperplane $M$ containing $B_h$.
On each nonempty side of $M$ in $D$, the two labels give a disjoint
relatively closed cover of a connected set. One label therefore
occupies that entire side. Since $D$ has interior, $D\setminus M$
is dense in $D$. If only one side occurred, or if the same label
occupied both, closedness would force that label to contain $D$.
Both exclusive states occur, so the sides have opposite labels.
Every point of $D\cap M$ is a limit from each side along segments.
Orienting an equation $a_h=0$ of $M$ accordingly gives
\[
 P_h=D\cap\{a_h\ge0\},\qquad N_h=D\cap\{a_h\le0\}.
\]
Conversely, for any such cut across a bounded closed $D$, enclose
$D\cap M$ in a parallelepiped in $M$ and use the construction above.
For rational cuts of a full-dimensional rational polytope we may use
a rational simplex, a rational origin and basis in each $M$, and
a large rational box in that basis. All auxiliary sets are then
rational polytopes.

\subsection{Pencils of six rows}

Six pairwise nonproportional linear forms on $\R^2$ cut the unit
circle into twelve open arcs. Their strict sign vectors are the
\emph{chambers}. At each endpoint there is a \emph{ray} vector
with one zero. In circular order each index changes sign once in
a half-turn, and the order repeats in the next half-turn. On six
pairs in $D$ we allow precisely these chamber and ray vectors and
the all-zero vector as possible patterns, and require a witness
for each chamber. We call this a pencil specification.

\begin{lemma}[Pencil lemma]\label{lem:pencil}
The six affine functions in a pencil span a two-dimensional space,
and any two are independent. In the open case there is an affine
plane in which all six separators meet at a point of $D$. On each
separator in this plane the prescribed ray vectors occur on short
segments issuing from the common point, with that point deleted.
The open assertion applies also inside a relatively open convex
part of an affine subspace witnessing all twelve chambers, with
the functions restricted to that subspace.
\end{lemma}
\begin{proof}
Every pair of functions realizes all four strict sign combinations.
In the closed case strict witnesses can be moved a small distance
towards an interior point of $D$. The image of $\inter D$ under
any two functions therefore meets every open quadrant. It contains
zero in its interior, since a closed half-plane through zero misses
an open quadrant. The common zero flat thus has codimension two
and meets $\inter D$. By exactness and the list of allowed patterns,
all the other functions vanish on the part of this flat in $\inter D$.
This proves the assertion for closed sets.

For open sets we give the argument of D'Ambrosio
\cite[Lemmas~2--3]{DA}. First suppose the ambient space is a plane.
Let $M_i$ be the separator line of pair $i$. Join witnesses of two
consecutive chambers differing at $i$. The five unchanged labels
persist all along the segment, so its intersection with $M_i$
has the prescribed ray vector by \eqref{eq:zero}. The opposite
transition gives another such point on $M_i$. Call them $Q_i^-,Q_i^+$.
They are strictly opposite in every other sign. Thus $M_i,M_j$
cross in the interior of both corresponding segments. At a crossing
two zero states force all six.

On $[Q_i^-,Q_i^+]$ the two ray vectors occupy relatively open
intervals at the two ends. Each interval is the intersection of
the segment with five open convex labels. The remainder $I_i$ is
a closed interval of all-zero states containing all crossings on
$M_i$. Let $K$ be the convex hull of the endpoints of the six
intervals. We show that $K$ is a point.

Suppose otherwise. At a vertex $v$ of $K$, let $J$ index the
lines through $v$. The vertex is an endpoint of at least one
$I_i$. By the crossing property and extremality it is an endpoint
on every line through it. Suppose $|J|\le3$.
Each $I_i$ with $i\in J$ is then nontrivial, since a singleton
would put all five crossings on $M_i$ at $v$.

For each $i\in J$ mark the ray vector occurring
immediately beyond $v$ on $M_i$, away from $I_i$. All the marks
agree outside $J$, since those separators miss $v$. In the original
circle the common outside signs describe a single sector of angle
less than $\pi$. It contains one marked ray for each $i\in J$,
and no other rays. Its boundary rays belong to two distinct outside
indices $j,k$. Fix $i\in J$. The boundary rays have opposite
$i$-signs. They also share a signed label $W$ with the marked ray
of $i$, coming from a third outside index. In particular $v\in\cl W$.

Choose a linear functional strictly maximized over $K$ at $v$.
On $M_j,M_k$ the two boundary patterns occur arbitrarily close
to the appropriate endpoints of $I_j,I_k$. Both endpoints are
different from $v$. Choose points with these patterns strictly
below the maximum. Their segment lies in $W$ and crosses $M_i$
at a point $p$ still below the maximum. On $M_i$ the direction
from $v$ to $p$ is therefore the direction into the nontrivial
interval $I_i$. Openness and convexity give $(v,p]\subset W$,
contradicting the zero states on $I_i$. Every vertex lies on at
least four lines. Two vertices would share two distinct lines,
which is impossible. Hence $K$ is one point and the required rays
issue from it.

In higher dimension number the chambers cyclically from $0$ to
$11$ and join witnesses of $0,4,8$ in a triangle. On each edge
two common signs persist. Indeed, if the four flips along the
corresponding arc have indices $i_1,i_2,i_3,i_4$, then the preceding
and following flips have the two remaining indices, since the
order repeats every six flips. The two fixed signs cut out exactly
the sector between these bounding rays. It contains five chambers
and the four intervening rays. Each changing pair has a nonempty closed gap
between its two open signs along the edge. The four gaps are
disjoint, since two zeros would force all six. They leave five
nonempty intervals of strict signs, all distinct because each
pair changes just once. Thus the edges witness every chamber.
The triangle cannot be collinear, since two affine functions on a
line have at most three strict sign combinations.

Apply the planar result in the plane of the triangle. The first
two functions have independent linear parts on this plane. Translate
the triangle by a vector parallel to their common zero flat.
Choose one witness from each of the twelve chambers on the edges.
By openness all twelve retain their strict labels under every
sufficiently small such translation. The unique common zero of
the first two restrictions translates by the same vector. The planar result puts this translated point
on all six separators. Hence all six functions vanish on a relatively
open part of the flat and belong to the span of the first two.
The argument uses only relative openness in the ambient affine
space under consideration.
\end{proof}

We can now impose a signed dependence on three distinct projective
rows. If the coefficients in their relation are nonzero, their signs
and the opposite signs are exactly the two strict triples missing
from the rank-two arrangement. The pencil forces the other six
triples to occur. It therefore determines the coefficient signs
up to simultaneous reversal. To compute a pencil for a given
relation, rescale the three rows positively to make the coefficients
$\pm1$. In the basis of the first two rescaled rows adjoin the
three rows $(1,2),(1,3),(1,4)$. The circular list is now rational
and computable. Each use of this construction has fresh auxiliary
pairs, so the prescribed relation entails no constraint on the
magnitudes of its coefficients.

\subsection{A projective frame}

Let $\widehat p=(p,1)$ denote the homogeneous lift of $p\in\R^d$.
We regard affine functions as rows acting on these lifts. On the
target space $\R^4$ use coordinates $(X,z)=(x,y,w,z)$ and identify
$H=\{z=0\}$ with the $\R^3$ of Section~\ref{sec:test}. In particular
$\vtx(t)$ in $\R^4$ has last coordinate zero. A row $h$ is
\emph{calibrated} if its separator satisfies
\begin{equation}\label{eq:cal}
 a_h(p)=\gamma_h hF\widehat p,\qquad \gamma_h>0,
 \qquad F\colon\R^{d+1}\longrightarrow\R^4
\end{equation}
for a common surjective linear map $F$. For $d=3$ this map is
invertible. A larger ambient space may leave a kernel, and we
will work in the image of $F$.

\begin{lemma}\label{lem:frame}
Any finite list of nonzero rational rows in four coordinates can
be calibrated by a computable specification. In the converse
construction one may use the affine chart $g(X,z)=1$ for a rational
row $g$ arbitrarily close to
\[
 g_0(X,z)=y+w+z/2 .
\]
One may take $D$ to be a sufficiently large box in this chart,
with extra box factors in dimensions above three.
\end{lemma}
\begin{proof}
We use the frame of \cite[Lemma~4]{DA}. Introduce the four coordinate
rows $e_i$, their six pair sums, and the total sum. Require each
pair sum to be a positive combination of its two rows, using a
signed dependence. For every partition into two pairs require the
total to be a positive combination of the corresponding sums.
Require witnesses for the fifteen strict coordinate orthants other
than the all-negative one. A nontrivial linear dependence would exclude two opposite
orthants. Take the signs of its nonzero coefficients, extend
arbitrarily at the zero coefficients, and reverse all signs for
the second orthant.
Hence the four rows are independent.

Using one partition, rescale the four separators by positive
factors so that their sum is the total row. These four rows now
define $F$. Comparing the coefficients in each of the three
partitions shows that all six pair sums are correct up to positive
scale. This gives a projective frame in the row space.

The intersection of two distinct projective lines through known
points can be prescribed by two signed dependences. The intersection
remains unique in the larger row space if $d>3$. Here are explicit
constructions to see that all rational rows are reached. Use one
coordinate point $E$ as affine origin and the remaining three
$A,B,C$ as directions at infinity. Write $PQ$ for the projective
line through $P,Q$. In the $A,B$ plane the pair sums give both unit
points and the direction $A+B$. The line through $E+A$ and $E+B$
meets $AB$ at $A-B$. Given $E+nA$, construct
\[
 T_n=(E+nA)B\cap(E+B)A=E+nA+B.
\]
The lines from $T_n$ in directions $A-B$ and $A+B$ cut $EA$ at
$E+(n+1)A$ and $E+(n-1)A$. Interchanging axes gives all integral
points on both axes. Parallels then give $E+mA+nB$. For $mn\ne0$
its line with $E$ meets the line of height one at
$E+(m/n)A+B$. Projecting along $B$ gives every nonzero rational
coordinate on the first axis.

The same construction in the other coordinate planes supplies all
rational planar points. For $P=E+uA+vB\ne E$, put $I=EP\cap AB$.
The lines $PC$ and $(E+rC)I$ meet at $P+rC$. Axis cases are already
available. Varying the choice of $E$ covers all projective charts.
In these rational operations one reuses a known point whenever
the desired result is already present. Otherwise all triples used
to impose an intersection consist of distinct points. Rational
linear algebra gives the signs. When a row is needed in the
opposite orientation we interchange its two existing labels
and use the negative of the chosen separator.

For the converse, first assign all intended rows, including any
further pencils to be used. Choose $g$ with positive coefficients
near $g_0$, outside the finitely many pencil spans and individual
row lines. Such rational choices are dense in this open region.
The chart meets every required orthant. Each pencil restricts
to two independent coordinates there, so all chambers occur near
its common zero flat. Every single row takes both signs. Choose
an affine identification of the chart with $\R^3$ using rational
coordinates. In higher dimension take the product with
$\R^{d-3}$ and ignore the extra coordinates in the forms.
A box with rational endpoints can contain all the finitely many
witnesses in its interior. Intersect it with strict half-spaces in
the open case and weak half-spaces in the closed case, adding the
closed auxiliary labels above. For rational row data these choices
are rational polyhedral. The box may be enlarged to accommodate
any additional finite set of points in the chart.
\end{proof}

\section{Arithmetic and points of a section}\label{sec:arithmetic}

\subsection{Positive variables}

The frame lets us perform arithmetic on a projective line of rows.
In the plane spanned by $E=x$, $A=-w$ and $B=y$, write
\[
 [a,b]=E+aA+bB,\qquad D_*=A-B .
\]
To introduce a variable, prescribe a row on $EA$ with positive
coefficients of $E$ and $A$ by a signed dependence.
Normalizing the coefficient of $E$ to one gives $R_t=[t,0]$
for a unique $t>0$. In particular this row has the equation
$x-tw=0$ on points. The constant $R_1$ is calibrated by
Lemma~\ref{lem:frame}.

\begin{lemma}\label{lem:arithmetic}
Finite specifications can impose addition and multiplication
on positive variables and equality of two arithmetic expressions.
For given positive inputs all auxiliary rows can be chosen over
the field generated by those inputs.
\end{lemma}
\begin{proof}
For each new row in the left column below, impose its two
expressions in the middle columns by signed dependences. The right
column gives the resulting representative.
\[
\begin{array}{c@{\qquad}l@{\qquad}l@{\qquad}l}
 \text{Row} & \text{First line} & \text{Second line} & \text{Value}\\ \hline
 Y_b     & R_b-bD_*  & E+bB        & [0,b]\\
 P       & R_a+bB    & Y_b+aA      & [a,b]\\
 R_{a+b} & P+bD_*    & E+(a+b)A    & [a+b,0]\\[2pt]
 Q       & R_a+B     & Y_1+aA      & [a,1]\\
 S_a     & Q-E       & aA+B        & aA+B\\
 P'      & E+bS_a    & Y_b+abA     & [ab,b]\\
 R_{ab}  & P'-bB     & E+abA       & [ab,0]
\end{array}
\]
Only the coefficient signs are prescribed. They are fixed for
$a,b>0$. To see why this suffices, the first line for $Y_b$
has direction $A-B$ and meets the $B$-axis at height $b$.
Horizontal and vertical lines then locate $P$, and the same
direction $A-B$ projects $P$ onto the sum. For multiplication,
the line from $E$ through $Q$ has direction $S_a$ at infinity.
Its intersection with the horizontal line at height $b$ has
first coordinate $ab$.

Thus each pair of lines is distinct, and the two summands
defining each line are independent. Both coefficients are
nonzero, so each prescribed triple is admissible even when
$a=b$ or one input is $1$. Rows in unrelated triples may
coincide. Use fresh output labels at each operation. To impose
equality, add $1$ to each expression and use the same new output
row for the two additions. The normalization makes equality of
the two projective outputs equality of their values.
\end{proof}

Starting from $R_t=x-tw$, multiply $t$ by itself to obtain
$R_{t^2}$. Apply the rows for $Q$ and $S_a$ again, now with
$a=t^2$, to obtain $S_{t^2}=y-t^2w$. In the chart $w=1$ of $H$,
the common zero of $R_t$ and $S_{t^2}$ is $(t,t^2)$.

\subsection{Homogeneous images}

For any label $U\subseteq D$ define
\begin{equation}\label{eq:lift}
 C(U)=\{\lambda\widehat p\mid p\in U,\ \lambda>0\},\qquad
 \lft(U)=F(C(U)),\qquad S(U)=\cl\bigl(\lft(U)\cap H\bigr).
\end{equation}
Here a cone is stable under positive rescaling and need not
contain zero. The first two sets are convex cones, since a sum
of positive lifts is a positive lift of a convex combination.
We take ordinary Euclidean closure \emph{after} intersecting
with $H$. Even for closed labels the image need not be closed.

For a calibrated $h$ and $Y\in\lft(U)\cap\ker h$, choose
$Y=\lambda F\widehat p$ with $p\in U$. By \eqref{eq:cal}
we have $a_h(p)=0$, so $p\in Z_h$.
Using this same lift in the consequent gives the rule
\begin{equation}\label{eq:transfer}
 U\cap Z_h\subseteq V\quad\Longrightarrow\quad
 \lft(U)\cap\ker h\subseteq\lft(V)\cap\ker h .
\end{equation}
In particular $U\cap Z_z\subseteq P_{y-x}$ implies
$S(U)\subseteq\{y\ge x\}$ by continuity. The converse construction
uses the chart of Lemma~\ref{lem:frame}, where $F\widehat p$ is
the chart point itself, forgetting the unused coordinates.

\subsection{Marking a limit point}

A section of an open set is relatively open in the cutting
hyperplane. To reach a relative boundary point we prescribe
a segment in the section approaching it. The following variant
of the access argument in
\cite[Lemma~5]{DA} works also for rows depending on the inputs.

\begin{lemma}\label{lem:marker}
Let $q,r,s$ be independent calibrated rows on $\R^4$ with common
kernel $\R a$, and let $b$ be a calibrated row with $b(a)>0$.
Finite requirements on a label $U\subseteq D$ force
\[
 a\in\cl\bigl(\lft(U)\cap\ker q\bigr)
 \quad\text{in the open case},\qquad
 a\in\lft(U)\cap\ker q
 \quad\text{in the closed case}.
\]
For the converse suppose $g(a)>0$ and $a/g(a)$ lies in the
interior of the chart box. In the closed case it suffices that
this point belong to $U$. In the open case it suffices that
throughout $D$ the intended rows satisfy
\begin{equation}\label{eq:ray}
 b>0,\quad q=r=0,\quad s>0\quad\Longrightarrow\quad
 \text{membership in }U .
\end{equation}
Extra coordinates, when present, are ignored in these chart models.
\end{lemma}
\begin{proof}
In the closed case require a witness in
$U\cap J_b\cap Z_q\cap Z_r\cap Z_s$. Exactness puts its image
on $\R a$, and the strict $b$-sign selects the positive ray.

In the open case add a pencil on $r,s$ and four fresh pairs with
the pattern list of $r,s,s-r,s-2r,s-3r,s-4r$. Only $r,s$ need to be
calibrated in this pencil. Require each chamber in $J_b$ on both
strict sides of the $q$ pair. Also require
\[
 J_b\cap Z_q\cap Z_r\cap J_s\subseteq U .
\]
Join the two witnesses of each chamber. The six chamber labels
and $J_b=P_b$ persist up to and across the true separator of $q$.
Thus the relatively open convex slice of $J_b$ by that separator
witnesses all chambers. By Lemma~\ref{lem:pencil} the slice contains
a common zero of the $r,s$ separators. A short segment issuing
from this point along the actual $r$ separator in the slice,
with the initial point deleted, has states $Z_r,J_s$. The entire
segment is on the $q$ separator and hence lies in $U$ by the
required inclusion. At the initial point the image of the lift
is $\lambda a$ for some $\lambda>0$ by the $b$-sign. Rescaling
the segment images by $1/\lambda$ proves the assertion.

Conversely, $q,r,s$ give local coordinates at $a/g(a)$ on the
three-dimensional chart, since their joint kernel is transverse
to the chart's direction space. Choose the four auxiliary rows
as displayed. All the required chambers then occur on both sides
of $q$ close to the point, where $b>0$. The exact signs in this
model turn the inclusion into \eqref{eq:ray}.
\end{proof}

For an input $t$ use
\begin{equation}\label{eq:input}
 q=z,\qquad r=x-tw,\qquad s=y-t^2w,\qquad b=w.
\end{equation}
This forces $\vtx(t)\in S(U)$. In the open chart model,
\eqref{eq:ray} asks for the part in $D$ of the upward ray
above $(t,t^2)$ after normalization to $w=1$. For $t=0$ the
two rows $r=x$ and $s=y$ are available without arithmetic.

\section{Six projections for a unit translation}\label{sec:circuit}

A convex cone containing $P$ and $c$ contains $P+\alpha c$ for
every $\alpha>0$. If a target hyperplane determines $\alpha$,
this addition performs a central projection. More precisely, for
distinct linear hyperplanes $H',H''\subset\R^4$, with
$H''=\ker l$ and $c$ on neither hyperplane, the map
\[
 H'\longrightarrow H'',\qquad
 P\longmapsto P+\alpha(P)c,\qquad \alpha(P)=-l(P)/l(c)
\]
is a linear isomorphism. We need the sign $\alpha(P)>0$ at every
point to be transported. In addition each center must lie on the
positive side of the chart row so that it can be marked. These
two sign requirements guide the factorization of $A_\sigma$.

\subsection{A positive factorization}

\begin{lemma}\label{lem:mat}
For $\sigma\in\{-1,1\}$ there are rational hyperplanes
$H_0=H,H_1,\ldots,H_6=H$ and rational centers $c_k$ off
$H_{k-1}$ and $H_k$ with the following properties. The six
projections compose to $5A_\sigma$ on $H$, each $g_0(c_k)=1/2$,
and all six coefficients of projection are strictly positive
along the trajectory starting at $\vtx(t)$ for every real $t$.
\end{lemma}
\begin{proof}
A pair of projections can implement a rank-one change of a matrix.
We seek a decomposition $5A_\sigma-I=\sum_{i=1}^3 u_i h_i$ in
which $h_i\vtx(t)>0$ for all $t$ and $\tau(u_i)=1$, where
$\tau(X)=y+w$. The factor $5$ has no effect on rays. It makes
\[
 \tau(5A_\sigma-I)X=10\sigma x+4y+9w
\]
a sum of three independent rows positive on the parabola.
Put the three rows in $M$ and take the columns of
$W=(5A_\sigma-I)M^{-1}$ for the $u_i$. One such choice is
\[
 M=\begin{pmatrix}
 3\sigma&1&3\\5\sigma&2&4\\2\sigma&1&2
 \end{pmatrix},\qquad
 W=\begin{pmatrix}
 5\sigma&-\sigma&-3\sigma\\-3&5&-3\\4&-4&4
 \end{pmatrix}.
\]
Indeed $\det M=\sigma$, $WM=5A_\sigma-I$ and
$\tau W=(1,1,1)$. The quadratics $h_i\vtx(t)$ have positive
leading coefficients and discriminants $-3,-7,-4$.

Set $B_0=I$ and $B_i=B_{i-1}+u_i h_i$. To recover the coefficient
$h_iX$ from $B_{i-1}X$, use the rows
\[
 f_1=h_1,\qquad f_2=\tfrac15(4\sigma,3,-1),\qquad
 f_3=\tfrac14(0,1,1).
\]
Multiplication gives $f_i B_{i-1}=h_i$ and
$(1+f_1u_1,1+f_2u_2,1+f_3u_3)=(25,4,5/4)$. In particular
$B_i=(I+u_i f_i)B_{i-1}$ is invertible at every step.

For $i=1,2,3$ take the two projections determined by
\begin{equation}\label{eq:pair}
 \begin{aligned}
 H_{2i-1}&=\{(Y,z)\mid z=f_iY\}, & c_{2i-1}&=e_z=(0,0,0,1)\trans,\\
 H_{2i}&=H, & c_{2i}&=(u_i,-1).
 \end{aligned}
\end{equation}
The condition $1+f_i u_i\ne0$ keeps the even center off the
intermediate hyperplane. The other transversality conditions
follow from the last coordinates. Since $g_0=\tau+z/2$, both
centers have height $1/2$. The pair acts by
\begin{equation}\label{eq:trajectory}
 (B_{i-1}X,0)\longmapsto(B_{i-1}X,h_iX)
        \longmapsto(B_iX,0).
\end{equation}
Both coefficients are $h_iX$, and $B_3=I+WM=5A_\sigma$ as required.
\end{proof}

Let $T_k\colon H\to H_k$ denote the composite of the first $k$ projections, with
$T_0$ the identity. Choose rational defining rows $l_k$ for $H_k$,
using $z$ for every even index. For $P\in H_{k-1}$ write
$\alpha_k(P)=-l_k(P)/l_k(c_k)$. By \eqref{eq:trajectory},
all the functions $X\mapsto\alpha_k(T_{k-1}X)$ are positive on
a neighborhood of each $\vtx(t)$. The size of the neighborhood
may depend on $t$.

\subsection{Transport along the section}

Use six new convex labels $V_k\subseteq D$ in addition to $U$.
For the first step choose one of the requirements
\begin{align}
 U\cap Z_z\cap(D\setminus N_{2x-w})&\subseteq V_1
       &&\text{(restricted entry)},\label{eq:guard}\\
 U\cap Z_z&\subseteq V_1
       &&\text{(unrestricted entry)}.\label{eq:full}
\end{align}
The remaining requirements are
\begin{equation}\label{eq:chain}
 V_k\cap Z_{l_k}\subseteq V_{k+1}\quad(1\le k<6),\qquad
 V_6\cap Z_z\subseteq U .
\end{equation}
The threshold $2x-w=0$ lies strictly between parameters $0$ and
$1$. We use absence of the negative label in \eqref{eq:guard}
because a positive value of an open separator need not give
membership in its positive label.

For each $k$ mark $c_k$ in $V_k$ by Lemma~\ref{lem:marker} with
$b=g_0$. The approaching direction will matter in the converse.
Fix $X_*=(1,2,1)\trans$ and put $d_k=T_{k-1}X_*$. The vectors
$c_k,d_k$ are independent since $c_k\notin H_{k-1}$. For $q,r$
take a rational basis of the annihilator of $\spn(c_k,d_k)$.
Choose a rational $s$ with $s(c_k)=0$ and $s(d_k)=1$.
Then the three rows have common kernel $\R c_k$. Calibrate
all these rows and the defining rows of the hyperplanes.

\begin{lemma}\label{lem:transport}
Let $S=S(U)$. For any $X\in S$ satisfying
\[
 \alpha_k(T_{k-1}X)>0\quad(1\le k\le6)
\]
and, in the restricted case, $2x-w>0$, one has $A_\sigma X\in S$.
In particular, for unrestricted entry $A_\sigma$ carries a
neighborhood in $S$ of every $\vtx(t)\in S$ into $S$.
For restricted entry this holds whenever $t\ge1$.
\end{lemma}
\begin{proof}
Take $X_j\in\lft(U)\cap H$ tending to $X$. For restricted entry
$2x-w$ is eventually positive on this sequence. A lift witnessing
membership in $\lft(U)$ cannot then be in $N_{2x-w}$ under either
convention. Each lift has state $Z_z$ by \eqref{eq:zero} in the
open case and by exactness of the cut in the closed case.
The entry requirement therefore gives
$X\in\cl(\lft(V_1)\cap H_0)$.

Suppose $T_{k-1}X\in\cl(\lft(V_k)\cap H_{k-1})$. Choose $P_j$
in the intersection converging to $T_{k-1}X$. For large $j$,
$\alpha_k(P_j)>0$. We claim that
\begin{equation}\label{eq:add}
 P_j+\alpha_k(P_j)c_k\in\lft(V_k)\cap H_k .
\end{equation}
The hyperplane equation holds by construction. For closed labels
the center belongs to $\lft(V_k)$, so conic addition suffices.
For open labels the center belongs to $\cl\lft(V_k)$.
Here $C(V_k)$ is open in $\R^{d+1}$ by the change of variables
$(p,\lambda)\mapsto(\lambda p,\lambda)$ for $\lambda>0$, and
$F$ is a surjective linear map. Thus $L=\lft(V_k)$ is open.
An open convex cone satisfies $L+\cl L\subseteq L$. Indeed,
for $P\in L$ and $Q\in\cl L$, choose $Q'\in L$ close enough
to $Q$ that $P+Q-Q'\in L$, then add $Q'$. This proves
\eqref{eq:add} also in the open case.

Apply \eqref{eq:transfer} and \eqref{eq:chain} to the points of
\eqref{eq:add} before passing to the limit. This puts $T_kX$
in the closure of the next label's image intersected with $H_k$.
At the last step $5A_\sigma X\in S$, and positive rescaling gives
$A_\sigma X\in S$. All tests on $X$ within $S$ are strict inequalities.
Lemma~\ref{lem:mat} gives the neighborhood assertions.
\end{proof}

\subsection{Realizations by cylinders}\label{sec:forward}

We will use the same construction of the six labels for two different
model sections. The next lemma separates the choice of the section
from the implementation of the projections.

\begin{lemma}\label{lem:cylinders}
Let $K,L\subseteq H$ be convex cones, both open in $H$ in the open
case and both closed and containing zero in the closed case. Suppose
$X_*\in L$, $A_\sigma L\subseteq K$, and
\[
 \begin{cases}
 K\cap\{2x-w\ge0\}\subseteq L & \text{for restricted entry},\\
 K\subseteq L & \text{for unrestricted entry}.
 \end{cases}
\]
In the chart of Lemma~\ref{lem:frame} one can satisfy the corresponding
entry, the six center requirements and \eqref{eq:chain} by taking
\begin{equation}\label{eq:models}
 U=D\cap(K+\R e_z),\qquad
 V_k=D\cap(T_{k-1}L+\R c_k).
\end{equation}
Here intersection with $D$ denotes restriction to the chart box
and the sets ignore any extra coordinates. Rational polyhedral
cones give rational polyhedral labels for rational chart data.
\end{lemma}
\begin{proof}
Choose $g$ sufficiently close to $g_0$ to be positive on every
center, and take the box large enough to contain all normalized
centers in its interior. The cylinders in \eqref{eq:models} have
the required openness or closedness because each sum uses
complementary subspaces. In particular their defining conditions
are pulled back by linear projections, rational for rational data.

The main cylinder cuts $H$ in $K$ before restriction to the chart.
In the chart model the absence of $N_{2x-w}$ gives $2x-w\ge0$
in the open case and $2x-w>0$ in the closed case. Thus the assumed
inclusion gives entry. The other cylinders satisfy
\[
 \begin{aligned}
 (T_{k-1}L+\R c_k)\cap H_{k-1}&=T_{k-1}L,\\
 (T_{k-1}L+\R c_k)\cap H_k&=T_kL .
 \end{aligned}
\]
The second equality follows by taking the unique multiple of $c_k$
that lands on $H_k$. These identities give every inclusion in
\eqref{eq:chain}, since $T_6L=5A_\sigma L\subseteq K$.
Restriction to the same box preserves all the inclusions.

In the closed case $0\in L$, so the homogeneous cylinder
contains the ray through $c_k$. Its representative $c_k/g(c_k)$
belongs to $V_k$ in the chart. In the open case $q=r=0$ and $s>0$ in the center
construction describe $\R c_k+\pos d_k$. This lies in the
cylinder because $X_*\in L$. Lemma~\ref{lem:marker} therefore
provides all center requirements.
\end{proof}

The box only has to accommodate finitely many witnesses.
Indeed, if $g(P)=1$ and $\alpha>0$, then
\[
 \frac{P+\alpha c_k}{g(P+\alpha c_k)}
 =\frac{1}{1+\alpha g(c_k)}P+
   \frac{\alpha g(c_k)}{1+\alpha g(c_k)}\frac{c_k}{g(c_k)} .
\]
Each normalized step stays in the convex box. Even in the open
case, where the center may be a limit point of the label, the
argument for \eqref{eq:add} keeps the projected point in the label.

\section{The reduction and the complexity of one set}\label{sec:reduction}

\subsection{From a polynomial to a list of codes}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Replace each integer unknown by a difference of two positive integer
unknowns. Expand the polynomial, move terms with negative coefficients
to the other side and add $1$ to both sides, allowing either sum to
be empty before this addition. We obtain
\begin{equation}\label{eq:poly}
 P(t_1,\ldots,t_r)=Q(t_1,\ldots,t_r)
\end{equation}
with expressions built from positive variables, $1$, addition and
multiplication. The original polynomial has an integer zero exactly
when \eqref{eq:poly} has a positive integer solution.

Impose the equality on positive \emph{real} inputs by
Lemma~\ref{lem:arithmetic}. Introduce one label $U\subseteq D$
and the requirement
\begin{equation}\label{eq:chord}
 U\cap Z_z\subseteq P_{y-x}.
\end{equation}
Mark all inputs in $U$ using \eqref{eq:input}. Add the six
projections for $\sigma=-1$ with restricted entry, including their
center requirements. Use one common frame, calibrating all rational
rows needed in these constructions. Every step in writing the
specification uses only the polynomial and, in the closed case,
$d$. Lemma~\ref{lem:codes} produces the list.

\smallskip\noindent
\emph{Extracting a solution.}
In any realization of a listed code the arithmetic gives a positive
real solution of \eqref{eq:poly}. The marks give
$\vtx(t_i)\in S(U)$ for every input. Requirement \eqref{eq:chord}
and Lemma~\ref{lem:transport} give precisely the two conditions
\eqref{eq:test}. Thus each $t_i$ is an integer.

\smallskip\noindent
\emph{Realizing a solution.}
Fix a positive integer solution and choose an integer $N\ge2$
larger than all its inputs. Use the cone bounded below by the finite chain of chords
\begin{equation}\label{eq:finite}
 K_N=\{X\in H\mid w\ge0,\ -w\le x\le Nw,\
             \ell_j(X)\ge0\ \text{for }-1\le j<N,\ j\in\Z\}.
\end{equation}
At $w=1$ its lower boundary joins the consecutive points
$(j,j^2)$, since the slopes $2j+1$ increase and consecutive lines
intersect at their shared vertex. At $w=0$ the inequalities leave
only $x=0$, $y\ge0$.

For closed sets take $K=K_N$ and $L=K\cap\{x\ge0\}$.
For open sets make every inequality in \eqref{eq:finite} strict
to obtain $K$, and take $L=K\cap\{x>0\}$. Both choices give
$X_*=(1,2,1)\trans\in L$ and
$K\cap\{2x-w\ge0\}\subseteq L$. The inequality for $j=0$
gives the required sign in \eqref{eq:chord}. For each integer
input $m$ we have
\begin{equation}\label{eq:values}
 \ell_j(\vtx(m))=(m-j)(m-j-1)\ge0 .
\end{equation}
This supplies the closed mark. Since $-1<m<N$, increasing $y$
at $(m,m^2,1)$ makes every chord inequality strict and leaves the
other strict inequalities valid. This supplies the open mark.

The extra chord to the left of zero allows a step from $0<x<w$
in the open model. Indeed, for $X\in L$ the new coordinate $x-w$
lies between $-w$ and $Nw$, strictly in the open case. The identities
\[
 \ell_j(A_{-1}X)=\ell_{j+1}(X),\qquad
 \ell_N(X)=\ell_{N-1}(X)+2(Nw-x)
\]
give all the remaining inequalities, including the last one.
Thus $A_{-1}L\subseteq K$, as required in
Lemma~\ref{lem:cylinders}.

With the solution fixed, all arithmetic rows and pencil auxiliaries
can be taken rational. Since $g_0(\vtx(m))=1+m^2$ and
$g_0(c_k)=1/2$, choose a rational chart as in
Lemma~\ref{lem:frame} preserving these finitely many positive
signs. A rational box can now enclose the normalized marks and
centers and all sign witnesses in its interior. Equations
\eqref{eq:models} give bounded rational polyhedral labels, as do
the sign cuts and the closed auxiliary constructions. The finite
union is bounded, so the empty word occurs. This model realizes
one of the listed codes. The integer $N$ was chosen only in this
existence proof. It plays no part in computing the list.

\smallskip\noindent
\emph{Computability.}
The Davis--Putnam--Robinson--Matiyasevich theorem implies that
integer solvability is undecidable \cite[Theorem~6.4 and
Corollary~6.5]{P}. Solvability is computably enumerable by search,
so nonsolvability is not. An enumeration of nonrealizable codes
would semidecide nonsolvability by waiting until every code on
the finite list had appeared, accepting immediately for an empty
list. This proves the assertion for either convention and for
every intermediate class described after the theorem.

For open sets the requirements are independent of $d$. The frame
forces $d\ge3$. Extraction works in every finite dimension, and the
construction from a solution already works in dimension three.
\end{proof}

\begin{corollary}\label{cor:poly}
For either convention and fixed $d\ge3$, realizability by rational
polyhedral sets, by real polyhedral sets, and by semialgebraic
convex sets is computably enumerable and undecidable. Each problem
is complete among computably enumerable sets under disjunctive
truth-table reductions.
\end{corollary}
\begin{proof}
For rational polyhedra enumerate finite lists of rational affine
inequalities. For real polyhedra enumerate the numbers of inequalities
per label and quantify their real coefficients. For semialgebraic
sets enumerate the complexity bounds and the Boolean rules on signs,
again quantifying the coefficients.
Convexity, openness or closedness, and boundedness if required are
first-order conditions over the reals. Ask for a point with each
listed word and exclude points with any other word. Tarski's
decision theorem \cite{T} applies at each stage. For completeness,
every computably enumerable subset of $\mathbb N$ is Diophantine
over $\Z$ \cite[Theorem~6.4]{P}. Substituting the input in its
defining polynomial and applying Theorem~\ref{thm:main} gives
the required reduction.
\end{proof}

\subsection{The cost of describing the designated set}

A computable bound applying to all labels at once would make
the search in Corollary~\ref{cor:poly} finite for the corresponding
class of bounded descriptions.
To treat $U$ alone we need a test that never asks for a description
of the other sets.

\begin{proof}[Proof of Theorem~\ref{thm:complexity}]
Suppose a computable $b(n)$ suffices for any designated label
whenever a code on $n$ labels has a bounded rational polyhedral
realization.
Given \eqref{eq:poly}, compute the specification above and its
number $n$ of labels. For a proposed $U$ and matrix $F$, use \eqref{eq:lift} to write
\[
 E_{U,F}(t)\quad\Longleftrightarrow\quad
 \vtx(t)\in\cl\bigl(F(C(U))\cap H\bigr).
\]
If membership in $U$ is a polynomial sign rule, this predicate
is first-order over the reals. Explicitly, it says
\begin{equation}\label{eq:def}
 \forall\varepsilon>0\ \exists p\in U\ \exists\lambda>0
 \quad\bigl(z(F\widehat p)=0\ \land\
 \|\lambda F\widehat p-\vtx(t)\|^2<\varepsilon^2\bigr),
\end{equation}
where both conditions are under the same quantifiers.

For each sign rule of complexity at most $b(n)$, ask whether there
exist its coefficients, a matrix $F$ of size $4\times(d+1)$, and
positive real inputs satisfying \eqref{eq:poly} such that
\begin{equation}\label{eq:relaxed}
 \begin{aligned}
 &E_{U,F}(t_i)\quad(1\le i\le r),\\
 &\forall t\ \bigl(E_{U,F}(t)\ \Longrightarrow\ t^2\ge t\bigr),\\
 &\forall t\ \bigl(t\ge1\ \land\ E_{U,F}(t)\
      \Longrightarrow\ E_{U,F}(t-1)\bigr).
 \end{aligned}
\end{equation}
The coefficients, $F$ and the inputs are chosen once for the
whole sentence. Each occurrence of $E_{U,F}$ has its own
approximation witnesses. There are finitely many rules on the
sign vectors, and Tarski's theorem decides each sentence.

If \eqref{eq:poly} has a positive integer solution, a listed code
has a bounded rational polyhedral realization. Apply the assumed
bound to that code and its designated label $U$. In the resulting
realization, $U$ has complexity at most $b(n)$, and the extracted
data satisfy \eqref{eq:relaxed}.

Conversely, even a rank-deficient $F$ or a nonconvex candidate
$U$ cannot produce a false positive. For any solution of
\eqref{eq:relaxed} in the reals, the last condition applied
$\lfloor t_i\rfloor$ times gives $E_{U,F}(u)$ for the fractional
part $u$ of $t_i$. The second condition forces $u=0$. This
iteration is an argument about a solution of the sentence. Neither
the floor function nor an iteration count occurs in the sentence.
Thus the finite test would decide Hilbert's tenth problem.
\end{proof}

In particular there is no computable bound on the number of affine
inequalities needed per label, even allowing real coefficients.
The enumeration in Corollary~\ref{cor:poly} uses a finite description
of every set. It leaves open whether the affirmative instances for
arbitrary convex sets are computably enumerable.

\section{A code that determines the entire section}\label{sec:infinite}

To force an infinite chain of sides, keep the chord and allow both
translations everywhere along the parabola. The resulting section
will be the cone
\begin{equation}\label{eq:infinite}
 K_\infty=\{X\in H\mid w\ge0,\quad \ell_j(X)\ge0
                         \text{ for all }j\in\Z\}.
\end{equation}
We will derive all these inequalities from finitely many conditions on
the code.

\begin{proof}[Proof of Theorem~\ref{thm:tame}]
Use a common frame, one $U$ satisfying \eqref{eq:chord}, and a
single mark forcing $\vtx(0)\in S(U)$. Use two copies of the six
projections, with $\sigma=1$ and $\sigma=-1$, both with unrestricted
entry. Include all their center requirements. No variable rows are
needed.

\smallskip\noindent
\emph{Existence.}
For closed sets take $K=L=K_\infty$. For open sets take $K=L$
given by $w>0$ and $\ell_j>0$ for all $j\in\Z$. This is indeed
open in $H$. Near a point with $w>0$, the leading coefficient
of $j^2$ in
\[
 \ell_j(X)=wj^2+(w-2x)j+y-x
\]
is bounded away from zero and the remaining coefficients are locally
bounded. Thus all but finitely many inequalities hold strictly
throughout a small neighborhood. Both cones are convex and invariant
under $A_{\pm1}$ by the index shift in \eqref{eq:ell}. They contain
$X_*$, and \eqref{eq:values} gives the closed mark at zero or,
after raising $y$, the open ray above it.

Choose one chart and box for all finitely many requirements and
apply Lemma~\ref{lem:cylinders} to each copy. Their common main
label is $D\cap(K+\R e_z)$. Take the exact code of this bounded
model, in dimension three for the open case and in the prescribed
dimension for the closed case. This selects a code by its model
without enumerating the words of that model. Every open convex
realization of the open code in any finite dimension satisfies the
specification. For the closed code this holds in the chosen dimension.

\smallskip\noindent
\emph{Uniqueness of the section.}
Fix any realization of the specified type and any frame extracted
from it. Write $S=S(U)$ for the closed section in this frame.
Starting at $\vtx(0)$, Lemma~\ref{lem:transport} gives
$\vtx(j)\in S$ for every $j\in\Z$. For each fixed $j$, compose
$|j|$ local steps from $\vtx(j)$ back to $\vtx(0)$. Pull each
step's neighborhood back by the preceding partial composition.
The intersection of these finitely many relative neighborhoods
contains a neighborhood of $\vtx(j)$ in $S$ on which $A_{-j}$
takes values in $S$. No uniform radius in $j$ is needed. Lemma~\ref{lem:support} gives $\ell_j\ge0$
on \emph{all} of $S$. Dividing by $j^2$ and letting $j\to+\infty$
also gives $w\ge0$. Hence $S\subseteq K_\infty$.

Conversely, closedness gives
$e_y=(0,1,0)\trans=\lim_{j\to+\infty}j^{-2}\vtx(j)\in S$.
At $w=0$ the inequalities in \eqref{eq:infinite} force $x=0$
and $y\ge0$. At $w=1$ write $x=j+u$ with $j\in\Z$ and
$0\le u<1$. Then
\[
 (x,y,1)\trans=(1-u)\vtx(j)+u\vtx(j+1)+\ell_j(x,y,1)e_y .
\]
For a point of $K_\infty$ all coefficients are nonnegative.
Convexity and rescaling give $K_\infty\subseteq S$.

\Needspace{10\baselineskip}
The identity $S=K_\infty$ now gives
\[
 \{t\in\R\mid\vtx(t)\in S\}=\Z .
\]
Indeed \eqref{eq:values} includes each integer, and for a noninteger
$t$ the chord indexed by $\lfloor t\rfloor$ excludes $\vtx(t)$.
Formula \eqref{eq:def} defines this set using $U$ alone, with the
entries of $F$ as real parameters. These parameters can depend on
the realization. In an o-minimal expansion of the
real field every definable subset of the line is a finite union of
points and intervals. Thus $U$ cannot be definable in any such
expansion.
\end{proof}

In the finite construction a solution fixes how far the chain of
chords must extend. With both translations present there is no last
chord. A single mark and the inequality $y\ge x$ determine the
entire chain.

\end{document}